\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=14pt,headsep=9mm,footskip=13mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,fancyhdr,xcolor}
\definecolor{ink}{rgb}{.06,.19,.25}
\definecolor{accent}{rgb}{.02,.35,.34}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Cyclic self-isogenies and moment recovery for shifted primes},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathcal M}
\newcommand{\LL}{\mathcal L}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\mstar}{m_{\ast}}
\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Cyclic self-isogenies and moment recovery\\[4pt] for shifted primes\par}
\vspace{10pt}
{\large Rui Hao}\\[4pt]
28 December 2026
\end{center}
\begin{abstract}
Let $X=D^2$ and consider primes $p$ with $X/2<p+1<X$. We require
$p+2$ to be squarefree with all prime factors at least $z=X^{1/u}$
and congruent to $1$ modulo $3$, where $u\to\infty$ and $z\ge5$.
Half the number of cyclic self-isogeny kernels of degree $p+2$ on
the elliptic curve $y^2+y=x^3$ is then $2^k$, where $k=\omega(p+2)-1$.
The constant coefficient of the resulting generating polynomial counts
twin primes. With $\lambda=\log u$, we prove a marked divisor estimate
and compare the full quadratic form on polynomials of degree at most
$c\lambda$ with its Poisson counterpart. An explicit main term and a
linear combination of the first $(2+o(1))\lambda$ positive-order binomial
moments recover the twin count up to $o(X/\log^2 X)$. Two integer models
show that the leading constant $2$ is sharp for recovery from initial
moments under these statistical bounds. We give a sufficient matrix
inequality for a positive lower bound at the density scale. Under the
Riemann hypothesis we also express the normalized count in terms of a
signed correlation of zeta zeros. The required lower bounds remain open.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 11N36.
Secondary 11N25, 11G15, 11M26.}

\section{The counting problem}
Let $D$ tend to infinity through integers. Put $X=D^2$, $\ell=\log X$,
$S=X/\ell^2$. Use the open window $X/2<h<X$ throughout, and write
$p=h-1$, $n=h+1$. Our target is
\[
 T_D=\#\{h:\ p,n\ \text{both prime}\}.
\]
Every sufficiently large twin midpoint lies in such a window with
$D=\lfloor\sqrt h\rfloor+1$. Thus $T_D>0$ for unbounded $D$ is equivalent
to infinitude of twin primes. Positive $\limsup T_D/S$ is a stronger
quantitative target.

Let $\chi$ be the nonprincipal character modulo $3$. Call a prime
$q\ge5$ split if $q\equiv1\pmod3$. Choose $u\to\infty$ with
$z=X^{1/u}\ge5$ and write $\lambda=\log u$. We allow arbitrarily slow
growth of $u$. In the auxiliary family $\A_z$ we require $p$ prime,
$6\mid h$, and $n$ squarefree with all prime factors split and at least $z$.
Put
\begin{equation}\label{hist}
 P(Z)=\sum_{h\in\A_z}2^{k} Z^k=\sum_{k\ge0} A_k Z^k,\qquad
 k=\omega(n)-1,\quad M_j=\sum_{k\ge0} A_k\binom{k}{j}.
\end{equation}
For all sufficiently large $D$, $A_0=T_D$ and every $M_j$ with $j>0$
is supported on composite $n$. Section~\ref{cm} explains the weight and
its relation to short Goldbach decompositions. The estimates below are
independent of any theorem counting the outer decompositions.

\subsection{Main results}
In products indexed by $q$ below, $q$ is prime. Set
\begin{align*}
 F_q&=1-\frac1{q-1}+\frac{1+\chi(q)}q,\qquad
 g(q)=\frac{1+\chi(q)}{q F_q},\qquad
 V(z)=\prod_{5\le q<z}(1-g(q)),\\
 B&=\frac{\pi}{2\sqrt3}\prod_{q\ge5} F_q(1-\chi(q)/q),\qquad
 I=\int_{X/2-1}^{X-1}\frac{\dd x}{\log x},\qquad A=\frac{BI}2 V(z).
\end{align*}
Extend $g$ multiplicatively to squarefree integers coprime to $6$.
The product for $B$ converges absolutely. Write $\|Q\|_y^2=\E Q(N)^2$
for $N\sim\Pois(y)$, and $\LL(f)=A^{-1}\sum_k A_k f(k)$.
For functions of a row we also use $\LL$ with the weight in \eqref{hist}.

\begin{theorem}\label{mass}
Uniformly in this range $A\asymp Su$ and, for every fixed $H>0$,
\[
 P(1)=A(1+O_H(u^{-H})),\qquad
 A_k\le CS\frac{(\lambda+C)^k}{k!}\quad(k\ge0)
\]
with an absolute $C$. There is an absolute $c>0$ such that, for
$1\le m\le c\lambda$ and every real polynomial of degree at most $m$,
\begin{equation}\label{comp}
 \LL(Q^2)=(1+O(\sqrt{m/\lambda}))\|Q\|_\lambda^2 .
\end{equation}
\end{theorem}
The growing dimension in \eqref{comp} requires control of the whole
quadratic form. Our proof stops a difference expansion when a product of
marked primes first crosses a cutoff and then averages the cutoff.

Define $\Delta f(x)=f(x+1)-f(x)$ and use the normalization
\[
 \e^{-yt}(1+t)^x=\sum_{i\ge0}C_i(x;y)t^i,\quad
 E_m(y)=\sum_{i=0}^m y^i/i!,\quad
 Q_m(x;y)=\frac{\sum_{i=0}^m(-1)^i C_i(x;y)}{E_m(y)} .
\]
\begin{theorem}\label{rec}
Take $y=\lambda+\log(2+\lambda)$ and
$\mstar=\lceil\lambda+\lambda^{2/3}\rceil$. Define
\begin{equation}\label{scalar}
 H_D(m)=A+\sum_{j=1}^{2m}\Delta^j(Q_m(\cdot;y)^2)(0)M_j .
\end{equation}
For an absolute $c_1>0$ one has
\[
 H_D(\mstar)=T_D+O(S\exp(-c_1\lambda^{1/3})).
\]
For any $m$ with $(m-\lambda)/\sqrt\lambda\to+\infty$ the error is $o(S)$.
In particular $\limsup H_D(\mstar)/S=\limsup T_D/S$.
\end{theorem}
Formula \eqref{scalar} replaces an unknown mass by a main term of
sufficient accuracy. The coefficients may be signed. The formula supplies
no positive lower bound and need not resolve a single twin pair.
Section~\ref{gram} gives a sufficient matrix inequality.

\begin{theorem}\label{models}
Let $J=\lfloor 2\lambda-8\sqrt{\lambda\log\lambda}\rfloor$.
For sufficiently large $\lambda$ there are two finite polynomials with
nonnegative integer coefficients divisible in degree $k$ by $2^k$.
Both satisfy the mass, coefficient and quadratic form estimates of
Theorem~\ref{mass} with the same $A,S,\lambda$.
Their binomial moments agree for $0\le j<J$.
One constant coefficient vanishes and the other is $\asymp S$.
\end{theorem}
Thus the leading order $2\lambda$ in recovery to additive $o(S)$ is sharp
in this model. No realization of these polynomials by shifted primes or by
the full system of divisor constraints is asserted.

\section{Cyclic kernels and the finite test}\label{cm}
\subsection{Multiplicities}
For $E:y^2+y=x^3$ over $\C$, let $v(N)=\ord_{Z=0}\Phi_N(0,Z)$,
where $\Phi_N$ is the classical modular polynomial, monic in the second
variable with one factor per cyclic subgroup of order $N$.
This convention includes repeated target invariants. In the analytic
construction the factors correspond to primitive index-$N$ sublattices
up to choice of basis, equivalently cyclic kernels by duality. The
product specializes with multiplicities even at $j=0$ \cite{sut}.
\begin{proposition}\label{kernels}
If $(N,6)=1$, then
\[
 v(N)=\frac16\#\{(a,b)\in\Z^2:a^2-ab+b^2=N,\ (a,b)=1\}
 =2^{\omega(N)}\ind_{\text{every prime dividing }N\text{ splits}} .
\]
For squarefree $N$ this is $R(N)=(1*\chi)(N)$.
\end{proposition}
\begin{proof}
Write $\mathcal O=\Z[\zeta_3]$, with $\zeta_3=\exp(2\pi i/3)$.
Choose a homothetic lattice $\Omega\mathcal O$ so that
$\wp'^2=4\wp^3+1$. The uniformization is $(\wp,(\wp'-1)/2)$.
Multiplication by $\beta=a+b\zeta_3\ne0$ gives every nonzero
endomorphism. The even function $\wp(\beta z)$ is rational in $\wp(z)$
of degree $\operatorname{Norm}(\beta)=a^2-ab+b^2$ by comparing degrees. Its associated
endomorphism has kernel isomorphic to $\mathcal O/\beta\mathcal O$.
The matrix $\left(\begin{smallmatrix}a&-b\\b&a-b\end{smallmatrix}\right)$
has first Smith invariant $(a,b)$. Thus the kernel is cyclic exactly for
a primitive pair. A kernel counted by the zero root gives an isomorphism
$E/C\simeq E$, with six choices differing by units. This explains the
division by six. In the Euclidean ring $\mathcal O$ any inert divisor
of the norm forces a common rational prime divisor of both coordinates.
At a split prime the entire prime power must go to one of the two
conjugate factors. The choices are independent. The last assertion
follows prime by prime.
\end{proof}
In particular $v(25)=0$ while $R(25)=1$, and $v(49)=2$.
The squarefree condition matters in using the multiplicity as a prime test.

\subsection{A restricted family of decompositions}
We recall the restricted family studied in \cite{hao}.
Fix $A_{\rm par}>0$, take integers $8\le D\le A_{\rm par}\log\log K$,
$K\le t<2K$, and put $M=\lcm(1,\ldots,D)$, $m_t=1+M(t+1)$.
Require $m_t$ composite and $p,m_t-h$ prime. If $n$ is prime put $r=1$.
Otherwise require $n=rs$ with primes $D^{0.602}\le r<D^{0.99996}$,
$s>D$. Finally $Y=(m_t+h)/r$ must be prime or a product of primes
$ab$ with $Y^{0.19}\le a<Y^{0.49999}<b$. Integrality follows from
$r\mid M$ when $r>1$. For the following tests require all prime factors
of $Y$ to exceed $D$, automatic for sufficiently large $K$ by the size
of $Y$ and the logarithmic range of $D$.

Both $p,n$ are coprime to $6$, so $6\mid h$ and $n,m_t+h$ are
$1\bmod6$. The latter two numbers are squarefree. With $v=v(n)$,
$v_+=v(m_t+h)$, their possible multiplicities are respectively
$0,2,4$ and $0,2,4,8$. A single prime in either position splits. Hence
\[
 \ind_{r=1}=\frac{v(4-v)}4,\qquad
 \ind_{m_t+h\ {\rm prime}}=\frac{v_+(v_+-4)(v_+-8)}{24}.
\]
The weight in \eqref{hist} is $v(n)/2$ on $\A_z$. That family admits
longer factorizations and drops inert pairs. For large $u$ we have $z<X^{0.301}$, so a split
pair from this family is retained with weight two.

The weight-two form for $E$ is $\eta(3\tau)^2\eta(9\tau)^2=\sum a_j
\e^{2\pi ij\tau}$ of level $27$ \cite{lmf}. At each prime $q\ge5$
the tangent $y=0$ at $(0,0)$ meets the cubic with multiplicity three.
This point has order three, so $a_q=q+1-\#E(\mathbb F_q)\equiv q+1\bmod3$.
Multiplicativity gives $a_N\equiv v(N)\bmod3$ for squarefree $(N,6)=1$.
The inner residue $2$ detects $r=1$. Joint residues $(2,2)$ detect
primality of both outer terms, since after $r=1$ the right side has at
most two factors. The outer residue alone confuses $8$ with $2$.

\begin{center}\small
\begin{tabular}{@{}rrrrlrr@{}}
\toprule
$t$ & $h$ & $r$ & $m_t-h$ & $m_t+h$ & $(v,v_+)$ & $(a_n,a_{m_t+h})$\\
\midrule
115 & 72 & 1 & 292249 & $292393$ & $(2,2)$ & $(-7,38)$\\
115 & 90 & 7 & 292231 & $7\cdot37\cdot1129$ & $(4,8)$ & $(-5,737)$\\
100 & 60 & 1 & 254461 & $19\cdot13399$ & $(2,4)$ & $(-1,-1316)$\\
\bottomrule
\end{tabular}
\end{center}
Here $D=10,K=100,A_{\rm par}=7$. The centers are
$292321=67\cdot4363$ and $254521=199\cdot1279$.
The first two rows give a collision at the same center. The third
shows why $r=1$ still leaves a primality condition on $Y$.
For $h=90$ the inner factorization is $91=7\cdot13$. The entries
can be checked by trial division and
$a_q=-\sum_{x\bmod q}(\frac{1+4x^3}{q})$.

Write $C_\star(h;K)$ for the admissible count of $t$ at $h$.
The number of pairs with $r=1$ is
\[
 N_{\star,1}=\sum_{\substack{X/2<h<X\\h-1,h+1\ {\rm prime}}} C_\star(h;K).
\]
For sufficiently large $D$ and $K$ in the stated range, summing the
uniform per-offset estimate in \cite[Theorem 1]{hao} gives
$N_{\star,1}\asymp T_D K(\log D/\log K)^2$ with constants depending on
$A_{\rm par}$. Only per-offset existence is needed to lift arbitrarily
large twin midpoints to this family. The converse is immediate from
$h>X/2$. No assertion about the distribution of $r=1$ follows from
the total count over all labels.

A cancellation estimate for ordinary Fourier coefficients is available
from \cite[Theorem 1.3]{abl}, with shift $2$ and normalization
$a_{p+2}/\sqrt{p+2}$. The residue tests above instead use a nonlinear
function of the coefficients. Even the signed statistic on $\A_z$
satisfies $\chi(a_n)=(-1)^{k+1}$, so that one parity sum still groups
$k=0$ with every positive even $k$. We keep the multiplicities through
the binomial moments in \eqref{hist}.

\section{A marked divisor estimate}\label{dist}
Here $\tau$ denotes the divisor function, and a star restricts to
squarefree $d$ with $(d,6)=1$. Write $A_z(d)$ for the sum of the weights
in \eqref{hist} over $d\mid n$.
\begin{lemma}\label{marked}
For some fixed $\theta>0$ and any fixed $b,H>0$,
\begin{equation}\label{level}
 \sum_{d\le X^\theta}^{*}\tau(d)^b
 \left| A_5(d)-\tfrac12 BI g(d)\right|\ll_{H,b}X\ell^{-H}.
\end{equation}
\end{lemma}

\subsection{The distribution input}
We spell out the order of summation needed for the proof. For
$X/3\le x\le X$ and $0\le Q\le2\sqrt X$ let
\[
 E_w(x,Q)=\sum_{\substack{q\le Q\\(q,6w)=1}}\chi(q)
 \left(\sum_{\substack{j\le x,\ j\equiv2\bmod3\\ j\equiv-2\bmod wq}}\Lambda(j)
       -\frac{x}{2\varphi(wq)}\right).
\]
Here $q$ ranges over integers. For a sufficiently small fixed $\nu>0$,
\begin{equation}\label{input}
 \sum_{\substack{w\le X^\nu\\(w,6)=1}}\tau(w)^b
 \sup_{x,Q}|E_w(x,Q)|\ll_{b,H}X\ell^{-H}.
\end{equation}
For fixed $x,Q$ apply Blomer, Grimmelt, Li and Rydin Myerson
\cite[Proposition 6.1]{bgl}. With their exponent $\varpi$, take
$0<\nu<\min(\varpi/2,1/10)$. Use auxiliary modulus $3w$, coefficient
$\tau(w)^b$ on the indicated support and zero elsewhere, and
$a_1=-2,a_2=1$. Take $c=3$ and subtract the estimates for the two classes
$c_0=1,2$ by the triangle inequality. The residue in their supremum is
$2\bmod3$ and $-2\bmod w$, a unit by the Chinese remainder theorem.
Their coprimality condition is $(q,6w)=1$. We have
$3w\le x^\varpi$, $Q\le x^{1/2+\varpi}$ for all sufficiently large $X$.
The prime number theorem replaces the unrestricted coprime Mangoldt sum
by $x+O_L(X\ell^{-L}+\ell^2)$ for arbitrary fixed $L$, since removing
the prime divisors of $3wq$ costs $O(\ell^2)$. Division by
$\varphi(3wq)=2\varphi(wq)$ makes the total cost acceptable.
The absolute value is outside the signed $q$ sum. This is the place
where the power range for the additional modulus is essential. The
unconditional logarithmic range of \cite[Theorem 2.1]{abl} alone would
not give this application.

To move the supremum inside the $w$ sum, use mesh $X\ell^{-L}$ in $x$,
all integral $Q\le\ell^L$ and a geometric mesh of ratio $1+\ell^{-L}$
above this point. The number of mesh points is polynomial in $\ell$.
For an $x$ increment count at most $X\ell^{-L}/(3wq)+1$ integers
per progression. For a $Q$ increment the new moduli have reciprocal sum
$O(\ell^{-L})$. Using $\Lambda\le\ell$ and $s/\varphi(s)\ll\log(2s)$,
these changes cost in total
$O_b(X\ell^{C_b-L}+X^{1/2+\nu+o(1)})$. Here and below we use
$\sum_{n\le x}\tau(n)^b/n\ll_b\log^{C_b}(2x)$, by the Euler product.
Choose $L$ first and then a sufficiently large saving at the mesh points.
This proves \eqref{input}.

\subsection{Hyperbola and local factors}
\begin{proof}[Proof of Lemma~\ref{marked}]
Restrict $p$ to primes $2\bmod3$. Then $n=p+2$ is $1\bmod6$ and
\[
 \tfrac12\mu^2(n)R(n)=
 \sum_{a^2\mid n}\mu(a)\sum_{\substack{k\mid n\\k<\sqrt n}}\chi(k).
\]
For squarefree $n>1$ this follows by pairing divisors, and otherwise
the outer sum vanishes. The left side is exactly our weight including
zero for inadmissible $n$.

Take $0<\theta<\min(\nu/10,1/100)$. Truncate $a\le\ell^L$.
At most $O(X\ell^{-L})$ integers have a discarded square divisor.
After summing over $d$ the absolute weight per $n$ is at most
$\tau(n)^{b+3}$, so Cauchy--Schwarz and a divisor moment estimate give
the required saving for large $L$. Put $v=[a^2,d]$, with brackets
denoting least common multiple. Factor $k=\beta q$ uniquely with
$\beta\mid v^\infty$ (all its prime divisors divide $v$) and $(q,v)=1$.
Then $[a^2,d,k]=wq$, where $w=[v,\beta]$. Discard $\beta>X^{4\theta}$.
For each $a,d$, counting multiples of $k$ and summing $1/q$ costs at most
\[
 O\left(X^{1-2\theta}\ell
 \prod_{s\mid v,\ s\ {\rm prime}}(1-s^{-1/2})^{-1}\right)
 =X^{1-2\theta+o(1)}
\]
by inserting $(\beta/X^{4\theta})^{1/2}$. This saves a power even after
summing over $a,d$. The remaining $w$ are at most $X^{6\theta}$.

Partition the $p$ interval into $O(\ell^{L'})$ pieces of length
$O(X\ell^{-L'})$, freezing $\sqrt{p+2}$ at the left endpoints.
Each $k$ can give an error in only one piece, so the erroneous pairs
number $O(X\ell^{1-L'}+\sqrt X)$ by counting $p+2$ divisible by $k$.
Cauchy--Schwarz again suffices since even the sum of squared weights over
all pairs is bounded by $X$ times a fixed logarithmic power.

Now the upper limit $Y_0$ on $q$ in each piece is fixed and
$\asymp \sqrt X/\beta$. By \eqref{input} and partial summation the prime
sum can be replaced by its logarithmic integral with the progression
density. Indeed $a,d,\beta$ divide $w$, giving total weight at most
$\tau(w)^{b+3}$ per $w$ in each piece. The restriction on $q$ is
$(q,6w)=1$. Higher prime powers cost $X^{1/2+o(1)}$ since their
shifts by two have only divisor-power multiplicity. Open endpoints
have the same harmless treatment. The remaining main term uses
\[
 \sum_{\substack{q\le Y_0\\(q,6v)=1}}\frac{\chi(q)}{\varphi(q)}
 =L_v+O(\tau(6v)\ell/Y_0),\qquad
 L_v=\sum_{(q,6v)=1}\frac{\chi(q)}{\varphi(q)}
\]
by \cite[Lemma 5.2]{abl}. The error saves a power since
$\beta\le X^{4\theta}$ and $1/\varphi(w)\le1$. The measure of all
pieces combined is $I$. We have $L_v\ll\tau(6v)$ and
\[
 \sum_{\beta\mid v^\infty}\frac{|L_v|}{\varphi([v,\beta])}
 \ll \frac{\tau(6v)^C}{v},
\]
by summing the repeated local terms through the valuation of $v$ and
a geometric tail thereafter. Restoring larger $\beta$ uses the same
Rankin bound as before with a divisor-power loss. To restore larger
$a$ use $1/v=(a,d)/(a^2d)$ for squarefree $d$. Expanding
$(a,d)=\sum_{j\mid(a,d)}\varphi(j)$ bounds the weighted $d$ sum of
$(a,d)/d$ by $\tau(a)^{O_b(1)}\ell^{O_b(1)}$.
This gives a total cost $O_b(X\ell^{C_b-L/2})$.

The coefficient multiplying $I/2$ is now
$\sum_{(a,6)=1}\mu(a)\sum_{\beta\mid v^\infty}
\chi(\beta)L_v/\varphi([v,\beta])$. Factor out $L_1$ first, so the
remaining correction product converges absolutely. At a prime $s\ge5$
write $e_s=\ind_{s\mid d}$. The combined local sum is
\[
 \sum_{i=0}^1\sum_{j\ge0}
 \frac{(-1)^i\chi(s)^j}{\varphi(s^{\max(2i,j,e_s)})}
 =F_s g(s)^{e_s}
\]
with zeroth powers interpreted as $1$. The terms for $j\ge2$ cancel.
For the common character product use
$L(1,\chi)=\pi/(3\sqrt3)$, deleting the factor at $2$ by multiplying
by $3/2$. This gives $B g(d)$ as claimed.
\end{proof}

\subsection{Removing the small primes}
For $d$ supported on primes at least $z$ we obtain
\begin{equation}\label{sift}
 \sum_{\substack{d\le X^{\theta/2}\\q\mid d\Rightarrow q\ge z}}^{*}
 \tau(d)^b\left|A_z(d)/A-g(d)\right|\ll_{H,b}u^{-H}.
\end{equation}
Here and below $q\mid d$ in support conditions refers to prime divisors.
Indeed $g(q)=(1+\chi(q))/q+O(q^{-2})$ and $0\le g(q)<1$.
Mertens' theorem for fixed progressions gives $V(z)\asymp1/\log z$,
so $A\asymp Su$. Group $5\le q<z$ into the intervals
$[z^{2^{-i-1}},z^{2^{-i}})$, $i\ge0$. Each has bounded $g$ sum.
For the number $r_i$ of prime divisors of $n$ in group $i$, use
\[
 L_i=2\lfloor\theta u(i+1)/64\rfloor,\quad
 U_i=\sum_{j=0}^{L_i}(-1)^j\binom{r_i}j,\qquad V_i=\binom{r_i}{L_i}.
\]
Bonferroni gives $0\le\ind_{r_i=0}\le U_i\le\ind_{r_i=0}+V_i$.
Thus $\prod U_i$ is an upper bound and subtracting
$\sum_i V_i\prod_{j\ne i}U_j$ gives a lower bound. Only nonempty groups
are needed. Any small-prime product in this expansion is at most
$X^{\theta/8}$ since $\sum(i+1)2^{-i}=4$. Multiplicities are bounded
by one plus the number of prime factors, and $d$ is recovered uniquely
by size of its prime factors. Apply \eqref{level} with enlarged $b,H$.

In the independent model with inclusion probabilities $g(q)$ each
avoidance probability is bounded below by a fixed positive constant
and $\E V_i\le C^{L_i}/L_i!$. The sum of these errors is $O_H(u^{-H})$
for every $H$. Dividing each group bound by its avoidance probability
and multiplying proves the same relative error for the products.
Finally $\sum_d^* \tau(d)^b g(d)\ll_b u^{C_b}$ over the indicated
support and range, by the Euler product. Increase the saving to absorb
this factor. Since $u\le\ell$ the errors from \eqref{level} also suffice.
Taking $d=1$ proves the mass estimate of Theorem~\ref{mass}.

\section{Uniform comparison of quadratic forms}
\subsection{A largest prime factor bound}
For squarefree $d\le X^{\theta/2}$ with all primes split and at least
$z$, put $j=\omega(d)$ and $N_0=X/d$. If $d\mid n$ in $\A_z$, write
$n=dvP_0$, where $P_0$ is the largest prime divisor of $n/d>1$.
Choose $i\ge1$ with $N_0^{1/(i+1)}<P_0\le y_0=N_0^{1/i}$.
Then $v>N_0^{1-1/i}/2$ and the prime factors of $v$ do not exceed $y_0$.
For fixed $d,v$ the upper bound sieve for $P_0,dvP_0-2$ gives
\[
 \ll \frac{N_0/v}{\log^2(2N_0/v)}\frac{dv}{\varphi(dv)}.
\]
For example use \cite[Lemma 3.2]{tt} with sieve limit $(N_0/v)^{1/10}$.
At an odd prime there are two excluded classes unless it divides $dv$,
when there is one. The local correction $(q-1)/(q-2)$ differs from
$q/(q-1)$ by a convergent product. Count smaller $P_0$ trivially.
Using $N_0/v\ge P_0$ and including the weight, the bound becomes
\[
 \ll S\frac{2^j}{\varphi(d)}(i+1)^2
         \frac{2^{\omega(v)}}{\varphi(v)}.
\]
Multiply by $(2v/N_0^{1-1/i})^{1/\log y_0}\ge1$. Its constant factor
is $O(\e^{-i})$ since $y_0\ge5$. The new weights
$2q^{1/\log y_0}/(q-1)$ at split primes $q\le y_0$ differ from $2/q$
by $O(1)$ in total, by $\sum_{q\le y_0}(\log q)/q\ll\log y_0$.
The sum for $q\ge z$ is at most $\lambda+C$.
Taking $d=1$, choosing $k$ unordered distinct factors and summing
$(i+1)^2\e^{-i}$ proves the coefficient bound of Theorem~\ref{mass}.

We need a version retaining the small factors. For $z\le P\le X$ let
\[
 W_P=\#\{q\mid n:q<P,\ q\ {\rm prime}\}-1,\qquad
 v_P=\log P/\ell,\qquad s_P=-\log v_P.
\]
Suppose all factors of $d$ are at least $P$. For any real polynomial $R$,
\begin{equation}\label{partial}
 \LL(\ind_{d\mid n}R(W_P)^2)
 \ll C_0^j g(d)\E\big[R(Z)^2+R(Z-1)^2\big],\quad
 Z\sim\Pois(\lambda-s_P+C).
\end{equation}
Indeed the weight sums for factors of $v$ below and above the cut are
at most $\lambda-s_P+C$ and $s_P+C$, respectively. With $k'$ factors
below, $W_P=k'$ or $k'-1$ according as $P_0<P$ or $P_0\ge P$.
Summing the large factors freely and the smaller ones by their number
costs an exponential $\exp(\lambda+2C)$ times the displayed expectation.
This cancels $S/A$ up to constants, and $2^j/\varphi(d)\le C_0^jg(d)$.
An inert factor in $d$ gives zero on both sides.

\subsection{Differences in Poisson space}
In this section $C_i=C_i(\cdot;\lambda)$. Multiplying the two generating
series and taking the Poisson expectation gives $\exp(\lambda st)$,
whence
\[
 \E C_i(N)C_j(N)=\ind_{i=j}\lambda^i/i!,\qquad \Delta C_i=C_{i-1},
 \qquad C_{-1}=0.
\]
For $\deg Q\le m$ and $a=\sqrt{m/\lambda}$ this implies
$\|\Delta^i Q\|_\lambda\le a^i\|Q\|_\lambda$. For $a<1$ the backward
shift $(1+\Delta)^{-1}$ has norm at most $(1-a)^{-1}$ by the finite
geometric expansion. Normalize $\|Q\|_\lambda=1$. Set $F=Q^2$ and
$b=2a+a^2$. The identity
\[
 \Delta(fg)=(\Delta f)g+f(\Delta g)+(\Delta f)(\Delta g)
\]
expands $\Delta^j F$ as a positive linear combination of products
$(\Delta^i Q)(\Delta^l Q)$, whose coefficients weighted by $a^{i+l}$
sum to $b^j$. Cauchy--Schwarz and
$|R(0)|\le\e^{\lambda/2}\|R\|_\lambda$ give
\begin{equation}\label{diff}
 |\E\Delta^jF(N)|\le b^j,\qquad
 |\Delta^j F(-1)|\le \e^\lambda b^j/(1-a)^2
\end{equation}
with $a<1$ needed only for the second estimate. The expectation at
mean $\mu$ equals the expectation at $\lambda$ after application of
$\exp((\mu-\lambda)\Delta)$, as is seen on binomial polynomials.
In particular $\|Q\|_\mu^2\le\exp(b|\mu-\lambda|)$ for normalized $Q$.
All operator series terminate on polynomials.

Let $B_q$ for primes $z\le q\le X$ be independent Bernoulli variables
of means $g(q)$, $W=\sum B_q-1$, with expectation $\E_0$.
Write $d\mid\mathcal B$ for selection of all primes dividing $d$.
The expectation of $F(W)$ is obtained from the Poisson expectation
by applying $U(\Delta)$, where
\[
 U(t)=\frac{\prod(1+g(q)t)}{(1+t)\exp(\lambda t)} .
\]
For $b<1/2$ use the submultiplicative series norm
$|f|_b=\sum |[t^i]f|b^i$. Since $\sum g(q)=\lambda+O(1)$ and
$\sum g(q)^2=O(1)$, we have $|\log U|_b\ll b$, hence $|U-1|_b\ll b$.
By \eqref{diff}, $\E_0 F(W)=1+O(b)$.
Restricting the product to $q<P$ changes the linear coefficient of
$\log U$ by $-s_P+O(1)$ and gives $|U|_b\ll\exp(bs_P)$ for the
restricted series.

Use $W_P$ also for the corresponding restricted model sum minus one.
For $\M=\LL$ or $\E_0$, $j=\omega(d)$, $d\le X^{\theta/2}$ and all
prime factors of $d$ at least $P$, the two estimates give
\begin{equation}\label{both}
 \M(\ind_{d\mid\cdot}|\Delta^jF(W_P)|)
 \ll (C_1 b)^j g(d)v_P^{-b}.
\end{equation}
For the model use independence from $d\mid\mathcal B$, applying the
restricted series bound separately to squares of differences of $Q$.
For the actual family apply \eqref{partial} to the same differences
and use the change of mean and backward shift estimates.
In each case Cauchy--Schwarz on each product gives \eqref{both}.

\subsection{Averaging the first crossing}
Take $\alpha=\theta/12$ and retain primes $z\le q<X^\alpha$.
Their selected count minus one is $W^{\rm sm}$.
In the actual family $k-W^{\rm sm}$ is between zero and
$\lfloor1/\alpha\rfloor$. Newton expansion of this bounded random shift
gives $\LL(F(k)-F(W^{\rm sm}))=O_\alpha(b)$. Indeed bound its $j$th
binomial coefficient by $\binom{\lfloor1/\alpha\rfloor}j$ and use
\eqref{partial} with $d=1,P=X^\alpha$ on each difference product to
bound the mean absolute $j$th difference by $O_\alpha(b^j)$.
In the model deleting these primes changes the linear coefficient by
$O_\alpha(1)$, so $\E_0 F(W^{\rm sm})=1+O_\alpha(b)$.

For $\theta/8\le t\le\theta/4$ there is an exact expansion
\begin{align}
 F(W^{\rm sm})={}&
 \sum_{\substack{d\mid n\\d\le X^t}}\Delta^{\omega(d)} F(-1)
 +\sum_{\substack{d\mid n\\d>X^t\ge d/P^-(d)}}
     \Delta^{\omega(d)} F(W_{P^-(d)}).\label{cross}
\end{align}
Here $d$ uses only retained primes and $P^-(d)$ is its least factor
in the second sum. In the model replace divisibility by selection.
To prove \eqref{cross}, expand each selected translation $1+\Delta$
in decreasing prime order. Multiply the running product by the prime
when the difference is chosen. At the first crossing leave all remaining
translations intact. Their composition evaluates the difference at
$W_{P^-(d)}$. Each crossing product is at most
$X^{\theta/4+\alpha}<X^{\theta/2}$.

The expectations of the first sum differ by $O_H(\e^\lambda u^{-H})$
by \eqref{sift} and \eqref{diff}. A given crossing product with least
factor $P$ occurs for a set of $t$ of length at most $v_P$.
Average \eqref{cross} uniformly on the indicated interval. For either
measure the mean absolute contribution of the second sum is, by
\eqref{both}, at most a constant times
\[
 b\sum_{z\le P<X^\alpha} g(P)v_P^{1-b}
 \prod_{P<q<X^\alpha}(1+C_1 b g(q))
 \ll b\sum_{z\le P<X^\alpha} g(P)v_P^{1-(1+C_1)b}.
\]
Choose $c$ sufficiently small that the exponent is at least $1/2$.
The final sum is bounded by splitting $v_P$ dyadically and applying
Mertens' theorem on each interval. The left side of \eqref{cross}
is independent of $t$. Since $\e^\lambda=u$ and $m\ge1$, the errors
are $O(\sqrt{m/\lambda})$. This proves \eqref{comp} and completes
Theorem~\ref{mass}. When $m$ approaches $\lambda$, this argument
loses the positive exponent needed in the last sum.

\section{Recovery and a sufficient matrix inequality}\label{gram}
\begin{proof}[Proof of Theorem~\ref{rec}]
For mean $y$, orthogonality and $C_i(0;y)=(-y)^i/i!$ show by
Cauchy--Schwarz that the minimum of $\|Q\|_y^2$ over $\deg Q\le m$,
$Q(0)=1$, is $1/E_m(y)$, attained by $Q_m$. Subtract the $k=0$ term to get
\[
 \sum_{k\ge1}\frac{y^k}{k!}Q_m(k;y)^2
 =\frac{\Prob(\Pois(y)>m)}{\Prob(\Pois(y)\le m)}.
\]
Newton's identity $f(k)=\sum_j\binom{k}j\Delta^jf(0)$ applied to
$f=Q_m^2$ gives the exact signed error
\begin{equation}\label{err}
 H_D(m)-T_D=A-P(1)+\sum_{k\ge1}A_k Q_m(k;y)^2 .
\end{equation}
Eventually $y\ge\lambda+C$. By Theorem~\ref{mass} the nonnegative
last sum is at most $CS$ times the displayed probability ratio.
For $\mstar$ a Poisson Chernoff bound makes the ratio
$O(\exp(-c_1\lambda^{1/3}))$. It tends to zero whenever
$(m-\lambda)/\sqrt\lambda\to+\infty$. The remaining error is
$O_H(Su^{1-H})$ for every fixed $H$, proving both assertions.
\end{proof}

Use the basis $\psi_i=C_i(\cdot;\lambda)\sqrt{i!/\lambda^i}$,
$0\le i\le m$. Put $M'_0=A$ and $M'_j=M_j$ for $j\ge1$. Define
\[
 \widehat G_m(i,l)=\frac1A\sum_{j=0}^{i+l}
  \Delta^j(\psi_i\psi_l)(0)M'_j,\qquad
 G_m(i,l)=\LL(\psi_i\psi_l).
\]
Newton's formula gives $\widehat G_m-G_m=(1-P(1)/A)ww^{\mathsf T}$
where $w_i=\psi_i(0)$. The operator norm of this difference is bounded
by $|1-P(1)/A|E_m(\lambda)\ll_H u^{1-H}$, uniformly even in $m$.
For $m\le2\lambda$ the coefficient estimate and change of mean give
$\LL(Q^2)\ll\|Q\|_{\lambda+C}^2\ll\|Q\|_\lambda^2$, so
$\|\widehat G_m\|\ll1$. Choosing $c$ smaller if necessary gives
$L=\widehat G_{\lfloor c\lambda\rfloor}\ge I_{\rm id}/2$ for large $X$,
where $I_{\rm id}$ denotes the identity.

\begin{corollary}\label{schur}
Write $\widehat G_{\mstar}=\left(\begin{smallmatrix}L&B_1\\B_1^{\mathsf T}&D_1\end{smallmatrix}\right)$.
If $D_1-B_1^{\mathsf T}L^{-1}B_1\ge\epsilon I_{\rm id}$ along an unbounded
sequence of $D$ for a fixed $\epsilon>0$, then $T_D\gg_\epsilon S$ there.
\end{corollary}
\begin{proof}
Completing the square changes $(v,w)$ to $(v+L^{-1}B_1 w,w)$.
The map and its inverse are bounded uniformly. Thus the stated condition
is equivalent, up to a change of constant, to a positive uniform lower
bound for the full matrix. Use the vector of coefficients of
$Q_{\mstar}(\cdot;y)$ in the $\lambda$ basis. Its squared length is
at least $\e^{-\lambda}$ from the atom at zero. Evaluating the form
and multiplying by $A$ gives $H_D(\mstar)\gg_\epsilon A\e^{-\lambda}
\asymp S$. Apply Theorem~\ref{rec}.
\end{proof}
The lower bound in Corollary~\ref{schur} remains an additional
arithmetic hypothesis. Even positivity along the single direction at
the scale required in \eqref{scalar} has yet to be established.

\section{An obstruction from matching integer moments}
\begin{proof}[Proof of Theorem~\ref{models}]
We construct a perturbation vanishing to high order at $1$ while fixing
its value at zero. Put $\sigma=2\lambda$, $d=\lceil10\sigma\rceil$.
Give entire functions of finite Gaussian norm the inner product with
measure $(\sigma/\pi)\exp(-\sigma|t|^2)\dd A(t)$ on $\C$, with $A(t)$
denoting planar area. The monomials are orthogonal with squared norms
$j!/\sigma^j$. Let $V_\pm$ be spanned by
\[
 \exp(\pm\sigma t-\sigma/2)(t\mp1)^j,\qquad 0\le j<J.
\]
These are isometric translates of the first $J$ monomials by completing
the square. Orthogonality to $V_+$ means vanishing to order at least
$J$ at $1$, by translating back and inspecting Taylor coefficients.
The same holds at $-1$.

For any unit vector of $V_+$ the squared mass outside $|t-1|<1$ is at most
\[
 \delta=\e^{-\sigma}\sum_{j<J}\frac{\sigma^j}{j!}\le\lambda^{-16}.
\]
Indeed polar integration for the $j$th normalized monomial outside a
radius $r$ gives $\Prob(\Pois(\sigma r^2)\le j)$ and the angular cross
terms vanish. Use the Poisson lower tail bound with
$\sigma-J\ge8\sqrt{\lambda\log\lambda}$. The other subspace has the
same estimate about $-1$. The open disks are disjoint, so unit vectors
from opposite spaces have inner product at most $2\sqrt\delta$ in modulus.

Let $\Pi$ project onto polynomials of degree at most $2d$. Outside
$|t|<3$ each of the preceding unit vectors has squared mass
$O(\exp(-c_2\sigma))$ by the translated radius $2$ estimate.
A normalized monomial of degree $j>2d$ has more than half its mass
there, since $\Prob(\Pois(9\sigma)>j)<1/2$ by Markov's inequality.
Angular orthogonality gives $\|(1-\Pi)v\|\ll\exp(-c_3\sigma)\|v\|$
for $v$ in either space. Unit vectors of $\Pi V_+,\Pi V_-$ consequently
have mutual inner product of modulus at most $1/2$ for large $\lambda$.

Let $U$ be the projection of $1$ on $\Pi V_++\Pi V_-$. Its norm is
$O(\sqrt\delta)$. Indeed, evaluating the normalized translated basis
at zero gives squared projection $\delta$ for either original space,
$\langle1,\Pi v\rangle=\langle1,v\rangle$, and for $u_\pm\in\Pi V_\pm$
we have $\|u_++u_-\|^2\ge(\|u_+\|^2+\|u_-\|^2)/2$.
The projected sum is stable under reflection and coefficient conjugation.
Thus $1-U$ is even and real, is orthogonal to both original spaces, and
has constant term $1-\|U\|^2$. There is a real polynomial $q$ with
\[
 q(t^2)=\frac{1-U(t)}{1-U(0)},\quad q(0)=1,\quad
 q(Z)=(1-Z)^J R(Z),\quad \deg q\le d .
\]
By the monomial norms, for $1\le k\le d$,
\[
 |[Z^k]q|\ll\sqrt\delta\,\frac{(2\lambda)^k}{\sqrt{(2k)!}}
 \ll \lambda^{-7}\frac{\lambda^k}{k!},
\]
where $2^kk!/\sqrt{(2k)!}\ll k^{1/4}$.

Let $T$ be the nearest even integer to $A$ and $U_0$ the nearest
multiple of $2^d$ to $T\e^{-\lambda}$. Thus $U_0\asymp S$. Round each
coefficient of $U_0R$ to a multiple of $2^d$ and multiply by $(1-Z)^J$
to get $D_0$. Its constant coefficient is $U_0$ and the rounding
costs at most $2^{d+J}$ per coefficient. Uniformly for $k\le d$,
$\lambda^k/k!\ge\e^{-O(\lambda)}$. Since $\lambda\le\log\ell$ the
rounding cost is negligible compared with $S\lambda^{-7}\lambda^k/k!$.

Split $D_0=D_+-D_-$ into positive and negative parts. They have equal
mass at $1$ and $D_+(1)\ll S(1+\lambda^{-7}\e^\lambda)=o(T)$.
Add the same mass $T-D_+(1)$ to each polynomial in degrees $1$ through
$d$, proportionally to $\lambda^k/k!$. Round down to multiples of
$2^k$ and put the remaining even integer in degree one. The additional
rounding cost is at most $2^{d+1}$. The difference still vanishes to
order at least $J$ at $1$. This proves equality of the indicated moments.
The constant coefficients are $U_0$ and zero. Each total is $T$, with
relative error $O(1/A)$ against $A$.

In both arrays the coefficients in degrees $1\le k\le d$ are
$(1+O(\lambda^{-7}))T\e^{-\lambda}\lambda^k/k!$, since the omitted
Poisson upper tail is exponentially small. For $\|Q\|_\lambda=1$,
$\deg Q\le\lambda/4$, the possible change at zero after normalization
is $O(\e^{-\lambda}E_{\lfloor\lambda/4\rfloor}(\lambda))$, exponentially
small by the extremal identity. For $N\sim\Pois(\lambda)$,
\[
 \E Q(N)^2\ind_{N>d}
 \le \exp\big(-d+\lambda(\e-1)(1+2a+a^2)\big),\qquad
 a=\sqrt{\deg Q/\lambda},
\]
by weighting with $\exp(N-d)$ and changing the mean. This proves the
coefficient and low-degree estimates and finishes the construction.
\end{proof}

\section{A conditional localization at the zeros}\label{rh}
This section assumes the Riemann hypothesis for $\zeta$. It gives a
second expression for the same density-scale quantity. Write
$\rho=1/2+i\gamma$, using both signs and indexing every occurrence of
a zero separately. Choose real smooth $W_X(t)=\Phi_X(t/X)$ with
$0\le\Phi_X\le1$, supported in $(1/2,1)$ and equal to one on
$[1/2+\ell^{-4},1-\ell^{-4}]$, with $\Phi_X^{(j)}\ll_j\ell^{4j}$.
Put
\[
 G_\gamma(y)=\int_{-1/2}^{1/2}(y+v)^{-1/2+i\gamma}\dd v,\qquad
 \mathcal B_X=\{\gamma:X/\ell^6<|\gamma|\le X\ell^6\}.
\]
For indexed ordinates write $\gamma\ne_{\rm ind}\gamma'$ if their
indices differ, even when their values coincide. Define the ordered sum
\[
 \mathcal R_X=\Re\sum_{\substack{\gamma,\gamma'\in\mathcal B_X\\
 \gamma\ne_{\rm ind}\gamma',\ |\gamma-\gamma'|\le\ell^8}}
 \int_{\R} W_X(t)G_\gamma(t-1)\overline{G_{\gamma'}(t+1)}\dd t .
\]
\begin{proposition}\label{zeros}
Under RH, with $c_0=(3\log3-4\log2)/2$,
\[
 \frac{2T_D}{S}=1-c_0+\frac{2\mathcal R_X}{X}+O(1/\ell).
\]
Replacing $T_D$ by $H_D(\mstar)$ adds $O(\exp(-c_1\lambda^{1/3}))$.
\end{proposition}
\begin{proof}
For almost all $y\asymp X$ the explicit formula \cite{dav}
gives, with symmetric summation,
\[
 F(y)=\psi(y+1/2)-\psi(y-1/2)=1-Z(y)+O(X^{-3}),
 \qquad Z(y)=\sum_\gamma G_\gamma(y).
\]
Here $\psi(x)=\sum_{j\le x}\Lambda(j)$, and $F$ takes the Mangoldt
value of the nearest integer. Integrating $W_X(t)F(t-1)F(t+1)$ counts
the corresponding weighted pairs with edge error $O(X/\ell^2)$.
Higher prime powers cost $O(\sqrt X\ell^2)$ and the prime weights
are $\ell^2+O(\ell)$ with $T_D\ll S$. Each single $F$ integral is
$X/2+O(X/\ell^3+\sqrt X\ell^2)$ by the prime number theorem under RH.
As $\int_{X/3}^{2X} F^2\ll X\ell$, expansion gives
\begin{equation}\label{rhfirst}
 \ell^2 T_D=X/2+\int W_X(t)Z(t-1)\overline{Z(t+1)}\dd t+O(X/\ell).
\end{equation}

The Riemann--von Mangoldt formula gives $O(\log(2T))$ ordinates per
unit interval up to height $2T$ for $T\ge2$. Thus on any interval $J_0$
of bounded length,
\[
 \int_{J_0}\left|\sum a_\gamma\e^{i\gamma s}\right|^2\dd s
 \ll\log(2T)\sum |a_\gamma|^2 .
\]
Majorize the interval by a translated smooth bump, expand, and sum
the rapidly decreasing Fourier transform by rows. For $|\gamma|\le T$
use Cauchy--Schwarz in $v$ and put $s=\log(y+v)$ to bound the squared
$L^2$ norm of the sum of $G_\gamma$ on $y\asymp X$ by
$O(T\log^2(2T))$. For $T<|\gamma|\le2T$ use the two endpoint values
of $(y+v)^{1/2+i\gamma}/(1/2+i\gamma)$ instead. This gives
$O(X^2\log^2(2T)/T)$. Summing the high-frequency norms dyadically proves
$L^2$ convergence, consistent with the almost everywhere formula.
Discarding the two tails outside $\mathcal B_X$ costs
$O(\sqrt X/\ell^2)$ in norm and $O(X/\ell^{3/2})$ in \eqref{rhfirst}.

For two retained ordinates extract $t^{i(\gamma-\gamma')}$ and integrate
by parts $j$ times in $\log(t/X)$. Including the Jacobian, the amplitude
is $O(1)$ and its derivatives of order $j$ are $O_j(\ell^{6j})$ since
$|\gamma|/X,|\gamma'|/X\le\ell^6$. Each integral is therefore
$O_j(\ell^{6j}(1+|\gamma-\gamma'|)^{-j})$. With $O(X\ell^7)$ first
indices and $O(\ell)$ second indices per unit interval, gaps above
$\ell^8$ cost $O_j(X\ell^{16-2j})$. Take $j=10$.

For the same-index contribution put $f_t(y)=G_y(t-1)
\overline{G_y(t+1)}$. Removing the common phase $t^{iy}$ from the two
factors before conjugation gives
\[
 |f_t(y)|+X|f_t'(y)|\ll X^{-1}(1+|y|/X)^{-2}.
\]
Indeed differentiation inserts $\log(1+O(1/X))$ and one integration
by parts in each short integral gives the decay when $|y|>X$.
Partial summation against the zero counting formula replaces the
band diagonal at fixed $t$ by
\[
 \frac1{2\pi}\int_{\R} f_t(y)\log\frac{|y|}{2\pi}\dd y
 +O(\ell/X+\ell^{-5}),
\]
where the last error includes extending both tails.
Insert $\exp(-\varepsilon|y|)$ into the integral. Differentiating
$\Gamma(s)(\varepsilon-ix)^{-s}$ at $s=1$ and taking the real part
shows that the normalized Fourier kernel tends to $-1/(2|x|)$ at
$x\ne0$. Here $x=\log((t-1+v)/(t+1+w))$ stays away from zero for
each fixed $t$ on the two unit intervals. The regularized limit is
uniform there. Including the amplitudes gives
\[
 -\frac12\int_{-1/2}^{1/2}\int_{-1/2}^{1/2}
 \frac{\dd v\dd w}{2+w-v}+O(X^{-1})=-c_0+O(X^{-1}).
\]
Integrate against $W_X$ and use \eqref{rhfirst} and Theorem~\ref{rec}.
\end{proof}
Along $X=D^2$ the strict inequality
$\limsup 2\mathcal R_X/X>c_0-1$ is therefore equivalent under RH to
$\limsup T_D/S>0$. Locating the zeros on the critical line leaves this
signed inequality open.

\section*{Verification and contributions}
The accompanying Lean 4.19.0 files verify finite difference identities,
a product bound, integer Newton expansion, a mass substitution identity,
conditional recovery from finite weighted rows, and arithmetic examples.
The analytic estimates, complex multiplication and zero formula are
mathematical arguments outside the machine-checked part. The numerical
supplement checks finite instances independently of any asymptotic claim.
For example, $D=250$ and $z=5$ give
$P(Z)=348+572Z+164Z^2+8Z^3$. A separate integer example of degree $120$
has equal moments through order $6$ and constant terms $0$ and $2^{927}$.
This finite example illustrates the algebra of the construction with
a freely chosen order of vanishing.

The source archive includes four Lean files in \texttt{anc/lean/} and
five numerical programs in \texttt{anc/numerics/proof/}. Each supplement
includes a replay script and a run log. See \texttt{anc/README.json}
for instructions.

\clearpage
\smallhead{Author contribution and AI assistance}
Rui Hao proposed studying special Goldbach decompositions to approach the
twin prime conjecture. He directed the successive relaxations and
strengthening of the conditions and suggested the use of elliptic
functions.

OpenAI's ChatGPT and Codex developed the detailed mathematical arguments,
performed the calculations and proof checks, wrote and ran the Lean and
numerical code, and drafted the manuscript. The text was primarily
generated by AI.

Rui Hao has checked and understood parts of this work but has not
independently verified all the proofs. He has authorized public posting of
this version on Hexagon.

\smallhead{License}
Rui Hao grants Hexagon a perpetual, irrevocable, non-exclusive license
to archive and distribute this work under HEX NOAI 1.0. This license
grants no permission to train or fine-tune AI models on the manuscript
or its supplements.


\begin{thebibliography}{9}
\bibitem{abl} E. Assing, V. Blomer and J. Li,
\emph{Uniform Titchmarsh divisor problems},
\href{https://arxiv.org/abs/2005.13915}{arXiv:2005.13915}.
\bibitem{bgl} V. Blomer, L. Grimmelt, J. Li and S. L. Rydin Myerson,
\emph{Additive problems with almost prime squares},
Geom. Funct. Anal. \textbf{33} (2023), 1173--1242.
\href{https://arxiv.org/abs/2111.01601}{arXiv:2111.01601}, Proposition 6.1.
\bibitem{dav} H. Davenport, \emph{Multiplicative Number Theory},
third edition, revised by H. L. Montgomery, Springer, 2000.
\bibitem{hao} R. Hao, \emph{Two factor windows in short Goldbach
decompositions}, \href{https://hexagonmath.org/abs/2612.09930v1}{Hexagon 2612.09930v1} (2026).
\bibitem{lmf} The LMFDB Collaboration,
\href{https://www.lmfdb.org/EllipticCurve/Q/27/a/4}{Elliptic curve 27.a4}
and newform 27.2.a.a. See also C. Alfes-Neumann and M. Mertens,
\emph{On Kleinian mock modular forms},
\href{https://arxiv.org/abs/2306.14466}{arXiv:2306.14466}, Section 4.2,
for the eta product in the same isogeny class.
\bibitem{sut} A. V. Sutherland, \emph{Elliptic Curves}, MIT 18.783,
\href{https://math.mit.edu/classes/18.783/2022/LectureNotes16.pdf}{Lecture 16}
and \href{https://math.mit.edu/classes/18.783/2023/LectureNotes20.pdf}{Lecture 20}.
\bibitem{tt} T. Tao and J. Ter\"av\"ainen,
\emph{The Hardy--Littlewood--Chowla conjecture in the presence of a
Siegel zero}, \href{https://arxiv.org/abs/2109.06291v2}{arXiv:2109.06291v2},
Lemma 3.2.
\end{thebibliography}
\end{document}